\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}

\newcommand{\ResearchAdrian}{Adrián Castro Puertas}
\newcommand{\ResearchORCID}{0009-0002-2789-4772}
\ResearchSetup{Adaptive two-band inspection with one correction}{\ResearchAdrian}{Two-band inspection with one correction}{Statistics}{Preprint}
\hypersetup{pdfinfo={ORCID={\ResearchORCID}},pdfkeywords={ORCID \ResearchORCID}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\risk}{\mathcal R}
\newcommand{\one}{\mathbf 1}
\newcommand{\A}{\mathrm A}
\newcommand{\HH}{\mathrm H}
\DeclareMathOperator{\atanh}{atanh}
\begin{document}
\AddToHookNext{env/center/end}{%
  {\small\sffamily\href{https://orcid.org/\ResearchORCID}{ORCID \ResearchORCID}\par}}
\ResearchOpening
\begin{abstract}
A lot must be released if inspection finds at most one error, which is
then corrected. We bound the probability of release with too many errors
remaining or too much nominal value attached to them. We assume two
value bands, arbitrary fixed error placements and perfect binary inspection.
For a family with vanishing tolerance fractions we determine the limiting
minimax risk over a budget range containing the 5\% crossing. A single pair of rates in unknown
order is least favourable across all mixtures on the danger boundary.
The optimal response shifts a bounded fraction of the budget towards the
band of the first finding. It improves strictly on preselection if
the limiting ratio of smaller to larger band size is below one. For a designed lot of 20,000 records, separate
exact certificates give minimum initial caps of 730 for preselection,
628 for one planned reallocation and 617 for unrestricted feedback at
5\% joint risk. Allowing a 1\% chance of holding each lot with at most
one error reduces the preselection minimum to 622. The caps exclude
follow-up work on held lots.
\end{abstract}

\section{The inspection decision}\label{sec:question}

Imagine checking a register of proposed invoices before posting it.
A discrepancy in a date and a discrepancy in a total each make a
document erroneous. The register contains many small invoices and a
smaller number of large ones. The first error is repaired on the spot.
Should the next checks concentrate on invoices of the same size?

Suppose 16,000 records have amount 1 and 4,000 have amount 16.
The limits are 200 residual errors and 800 units of affected face
value, each 1\% of its original total. Reaching either limit is
unacceptable. With 16 small and 49 large errors the affected amount
is exactly 800. Finding \emph{either} kind of error makes this lot
acceptable. With 16 small and 50 large errors even repairing a large
one leaves 800. The probability of seeing a second error now matters.

We show that the first finding can reduce the required inspection cap
by 113 records in this example. A single planned opportunity to change
the allocation captures 102 of those 113. Our main theoretical question
is whether the gain persists in a family of lots when the allocation
must work against \emph{every} mixture of errors. The key step is to
identify one least-favourable contrast and prove that its response
also controls all the others.

\subsection{Risk and service}

Fix a complete frame of \(N\) distinct records, known nonnegative
amounts \(w_i\), and positive thresholds \(q,M\). The error set \(E\)
is fixed before the inspector draws an independent random seed.
Inspection reveals one binary label and corrects that record perfectly,
without affecting any other label. Each record costs one inspection.
The original weights and thresholds stay fixed. For a residual set \(F\)
put
\begin{equation}\label{eq:danger}
 D(F)=\one\left\{|F|\ge q \ \text{or}\ \sum_{i\in F}w_i\ge M\right\}.
\end{equation}
\newpage
\begingroup
\setlength{\parskip}{1pt plus 0.6pt}
For an initially inspected set \(S\) of at most \(B\) distinct records
and a release event \(G\), the risk of a policy \(\pi\) is
\begin{equation}\label{eq:risk}
 \risk(\pi)=\max_{E\subseteq\{1,\ldots,N\}}
 \Pr_\pi\bigl(G,\ D(E\setminus S)=1\mid E\bigr).
\end{equation}
The probability refers to a single inspection of this frozen lot.
The nominal amount on an erroneous record can be quite different
from the size of the discrepancy or the loss it causes.

By \emph{sure service} we mean release with probability one on every
lot having at most one initial error. This forces release on every
positive-probability terminal history with at most one finding. Indeed,
complete all uninspected labels as clean. The same seed choices and
observations reach that history on a lot covered by the promise.
Conversely, releasing through one finding fulfils the promise. Holding
on the second can only reduce risk. Without a service obligation,
holding every lot would achieve zero risk with no checks.

We can pad short plans to \(B\le N\) by choosing unused records and
holding if a second finding occurs. Additional corrections cannot
turn a safe residual into an unsafe one. This argument concerns the
feasibility of a cap. A hold can end initial inspection immediately.

A \emph{list} commits to all inspected identities before any labels
are seen. A \emph{two-block} policy chooses the first list, including
its size, before observing labels and selects the entire second list
after the first. An \emph{adaptive} policy may use every binary result
when choosing the next record. All three classes allow randomisation,
named records and fixed public covariates. Padding preserves these
classes, using the last block if needed. Choosing the time of the
interim look from the observed labels is outside the two-block class.

\subsection{What is already known}

Acceptance sampling controls rejection of good lots and acceptance
of bad ones \cite{truong}. Here the draw changes the lot.
Hu et al.\ \cite[Proposition~1 and Theorem~1]{hu} already evaluate
joint unsafe release after corrections in a fixed plan with fallback,
distinguishing it from conditional quality among releases.
Kato and Nakagawa \cite[Theorem~3.1]{kato} couple ordered populations
to check extreme counts for fixed tests. Here the count-only loss
with \(k\) initial errors and \(X\) hits is \(X\le\min(1,k-q)\).
Moving from \(q\) to \(q+1\) adds the singleton paths. Ordering the
hit counts alone cannot locate the worst lot.

Weighted audits \cite{shekhar} give confidence sequences for misstatement.
For a simple alternative and sampling with replacement, a greedy
stratified test maximises expected log growth \cite[Proposition~3]{spertus}.
These guarantees leave open the minimum cap for release through one finding.

Tao \cite[Theorem~4.1, Remark~4.2 and Sec.~5]{tao} studies estimation
of a common mean from the marks on responses. Consider his two contacts
with response probabilities \(a,b\) in unknown order. Choose the first
channel uniformly. Repeating it always and repeating it only after
a response both give probability \((a^2+b^2)/2\) of two responses.
Contacting each channel once gives \(ab\). A gain over a balanced
list can therefore disappear against a randomised list.

When the \emph{first} finding triggers a hold, feeding the rule only
clean labels produces a list with the same miss event for each seed.
Huang \cite[Propositions~9.1--9.2]{huang} proves this reduction and the
associated quota game. Anthony and Salehzadeh Nobari
\cite[Theorem~13]{anthony} use the clean path to bound the cost of
certifying coverage. This path leaves the search after a hit unspecified.

For two \emph{known} Bernoulli probabilities in unknown order, Chen,
Lin and Zhang \cite[Theorem~3.2 and final corollary]{chen} already solve
the problem of maximising the probability of at least two successes.
The best response depends on the supplied pair. We ask whether
the response to one pair attains a worst-case risk over \emph{all}
pairs equal to its risk on that pair alone. Sections~\ref{sec:limit}--%
\ref{sec:saddle} answer this question in the limit.
Sections~\ref{sec:finite}--\ref{sec:service} give separate finite
certificates and examine service and total work.
\par\endgroup

\section{A sharp limit for unknown error rates}\label{sec:limit}

For positive integers \(m,q,t\) with \(t\le q\), take \(mq\) records
of amount \(t^2\) in band \(\A\) and \(mt\) of amount \(q^2\) in band
\(\HH\). Thresholds \(q\) and \(M=tq^2\) both give a fraction
\(1/[m(1+t/q)]\) of the respective totals. The opening example has
\((m,q,t)=(80,200,50)\), with monetary units rescaled by \(1/2500\).

Put \(\rho=t/q\). At counts \(k,h\) the intensities \(u=k/q,\ v=h/t\)
give error fractions \(u/m,v/m\). For initial or residual counts,
danger means
\begin{equation}\label{eq:dangeruv}
 \max\{u+\rho v,\ \rho u+v\}\ge1 .
\end{equation}
On the half of this boundary with \(u\ge v\), the contrast \(K=u-v\) and sum \(L=u+v\) satisfy
\begin{equation}\label{eq:line}
 0\le K\le1,\qquad b=\frac{1-\rho}{1+\rho},\qquad
 L=1+b-bK,\qquad (u,v)=\tfrac12(L+K,L-K).
\end{equation}
Allow \(\rho=0\) as a limit. Write \(s=B/(2m)\) for scaled effort.

\paragraph{The shift policy.}
Alternate bands using independent uniform permutations until the
first error. Correct it and aim for \(m(s+d)\) total checks in its band,
rounding to the nearest integer and clipping to the reachable range.
Complete the split in any fixed order, holding on a second finding.
The shift \(d\) depends only on the sizes and budget.

For any \(u,v\ge0\), use \(L=u+v,\ K=u-v\) and define
\begin{align}
 g(y)&=u e^{-Ky}+v e^{Ky}=L\cosh(Ky)-K\sinh(Ky),\nonumber\\
 R_s(u,v;d)&=e^{-sL}\left[1+\int_0^s g(\min\{z,d\})\,dz\right].
 \label{eq:R}
\end{align}
On \eqref{eq:line} denote this function by \(R_s(K,d)\), suppressing
\(\rho\). The best shift for a given contrast is
\begin{equation}\label{eq:d}
 d_K=\frac{\atanh(K/L)}{K}\quad(0<K<1),
 \qquad d_0=\frac1{1+b},\qquad d_1=+\infty .
\end{equation}
For \(0<K<1\), \(g\) decreases to \(d_K\) then increases. It is
constant at \(K=0\) and decreasing at \(K=1\).

\begin{theorem}[Uniform two-band risk]\label{th:main}
Let \(7/2\le s\le5\). Set \(Q_K=\sqrt{L^2-K^2}\).
For \(0\le\rho<1\) there is a unique \(K_*\in(0,1)\) with
\(d_{K_*}\le8/5\) satisfying, with \(Q=Q_K\) and \(d=d_K\),
\begin{equation}\label{eq:root}
 sbQ\{2+(s-d)Q\}-(s-d)(bL+K)-\frac{1+b}{K}
       +\frac{dQ^2}{K}=0 .
\end{equation}
At \(\rho=1\) set \(K_*=0\). Write \(d_*=d_{K_*}\) and use subscripts
\(*\) for evaluation at \(K_*\). For all \(K\in[0,1]\) and \(d\ge0\),
\begin{equation}\label{eq:saddle}
 R_s(K,d_*)\le R_s(K_*,d_*)\le R_s(K_*,d).
\end{equation}
Define
\[
 V_\rho(s)=R_s(K_*,d_*)=e^{-sL_*}\{2+(s-d_*)Q_*\},
 \qquad F(s)=e^{-s}(1+s).
\]
For these lots let \(r_{\rm list},r_{\rm ad}\) be the infima of
\eqref{eq:risk} at cap \(B\) over lists and adaptive policies, respectively.
Both infima are subject to sure service, requiring release with probability
one on every lot with at most one initial error.
As \(m,t\) tend to infinity,
\begin{equation}\label{eq:rate}
 r_{\rm list}=F(s)+O(m^{-1}+t^{-1}),\qquad
 r_{\rm ad}=V_{t/q}(s)+O(m^{-1}+t^{-1})
\end{equation}
uniformly in \(q\ge t\) and the indicated budgets. A balanced list and
the shift policy with \(d=d_*\), respectively, attain these bounds to
the stated order. For \(\rho<1\) we have \(V_\rho(s)<F(s)\). At
\(\rho=1\) the values agree.
\end{theorem}

The right inequality of \eqref{eq:saddle} compares shifts. The
converse in \eqref{eq:rate} covers all adaptive policies, including
those that never alternate. It uses a pair of fixed error-count vectors
with the two orientations of \(K_*\), with a small rounding adjustment
to survive a correction. The left inequality controls the continuum of
other contrasts, so mixing contrasts cannot give a stronger limiting
obstruction.

\begin{corollary}[Minimum budget at \(5\%\)]\label{cor:cap}
Let \(s_F,s_\rho\) be the unique crossings of \(1/20\) by \(F,V_\rho\)
on \([7/2,5]\). The minimum integer caps are
\[
 B_{\rm list}=2m s_F+O(1+m/t),\qquad
 B_{\rm ad}=2m s_{t/q}+O(1+m/t).
\]
In particular, \(4.74386451<s_F<4.74386453\) and
\(4.00032638<s_{1/4}<4.00032640\).
\end{corollary}

At ratio \(1/4\) this gives a limiting reduction between \(15.67\%\)
and \(15.68\%\). Both tolerance fractions vanish in the theorem.
The constants in the error terms are not intended for staffing a
particular lot. The finite \(1\%\) example requires its own proof.

\subsection{Why two extreme placements do not suffice}\label{sec:stress}

Figure~\ref{fig:bands} illustrates \(\rho=1/4,\ s=4.1\). For errors
confined to one band, \(d=s\) puts all remaining checks in the band
of the first finding. At the two pure endpoints this gives
\(2e^{-s}-e^{-2s}<0.034\). Take instead
\((u,v)=(121/125,16/125)\). Here \(u+v/4=1\), but \eqref{eq:R} gives
\[
 e^{-sL}\left[1+\frac{u(1-e^{-Ks})+v(e^{Ks}-1)}{K}\right]
 \in(0.075,0.076).
\]
For \(q=4t\), take \(\lceil qu\rceil+1,\lceil tv\rceil+1\)
errors. Even after one correction the lot remains count-dangerous.
Thus the displayed limit is realised by actual joint false releases.
The same construction works at a pure endpoint, where one may leave
the zero band empty. At this effort the minimax limit is between
\(0.0456877\) and \(0.0456878\).

\begin{figure}[htbp]
\centering
\input{contrast.tex}
\caption{Limiting probability of at most one finding along
\eqref{eq:line}, computed from \eqref{eq:R} at \(\rho=1/4,\ s=4.1\).
The dotted line is the \(5\%\) target. The two dots mark the mixed
counterexample at \(K=0.84\) and the saddle at \(K_*\simeq0.88238\),
where \(d_*\simeq1.32575\). The balanced list uses \(d=0\).
The curves illustrate the proof and use no observations.}
\label{fig:bands}
\end{figure}

\section{Comparison with two Bernoulli streams}\label{sec:pair}

We first bound the cost of replacing sampling without replacement by
independent trials. We then prove the lower bound against all policies
at a single contrast. Throughout Sections~\ref{sec:pair}
and~\ref{sec:saddle}, \(m\ge2,\ t\ge20\) suffice for the finite
comparisons. In particular each band can supply all \(B\) inspections.

\subsection{From frozen placements to rates}

For upper bounds, the independent permutations make the risk depend
only on the two error counts. For lower bounds we may randomise the
placements uniformly and independently within each band at given
counts. The average risk under any such distribution is bounded above
by the worst risk. After fixing the policy seed and a possible history,
the labels on the unseen identities remain uniform given their totals.
Indeed, every completion that agrees on the inspected positions takes
exactly the same decisions along that history. This argument permits
identity-dependent choices in the converse.

The sampling comparison below also follows from D\"umbgen, Samworth
and Wellner \cite[Theorem~2]{dsw}. For \(t\ge20\) and \(r\in\{q,t\}\)
we have \(B-1\le mr/2\). Their total variation bound for a
hypergeometric count and its binomial analogue is at most \((B-1)/(mr)\).
Given the count, the ordered answers are uniform in both experiments.
Pre-generating \(B\) answers per band and feeding them to the policy
therefore costs at most the sum of the two bounds. We give a direct
proof that also accounts for rounding and the choice of probabilities.

\begin{lemma}[Uniform comparison]\label{lem:coupling}
For bounded \(u+v\), replace the two within-band draws through the
second hit by independent trials with hit probabilities
\(1-e^{-u/m},1-e^{-v/m}\). The change in the probability of at most
one hit by time \(B\) is \(O(1/t+1/m)\), uniformly over policies under
the uniform placements above. The same holds for prescribed bounded
rates \(u,v\) if the actual counts are
\(\lceil qu\rceil+1,\lceil tv\rceil+1\), whenever feasible.
\end{lemma}

\begin{proof}
In a band of size \(mr\), \(r\in\{q,t\}\), let the count be \(ra\).
After \(n\) visits and \(x\le1\) findings, the difference between the
conditional hazard and \(a/m\) is at most
\[
 \left|\frac{ra-x}{mr-n}-\frac a m\right|
 \le\frac{na/m+1}{mr-n}\le\frac{10a+1}{m(r-10)}.
\]
Rounding with the extra error changes the rate per record by at most
\(2/(mr)\). For any target intensity \(a_0\ge0\), replacing \(a_0/m\)
by \(1-e^{-a_0/m}\) costs at most \(a_0^2/(2m^2)\).
Use the same seed and fresh common uniform variables to generate both
histories until the first disagreement or second hit. Summing the
bounds for the first disagreement over at most \(10m\) steps proves
the claim. There is no requirement that \(m\) grow more slowly than
either count threshold.
\end{proof}

\subsection{The upper bound for a shift}

In the independent experiment the no-hit split, divided by \(m\),
is \((s,s)+O(1/m)\). For a sole hit in band \(\A\) at position \(j\)
set \(z_j=(B-j)/(2m)\). The final split is
\((s+Y_j,s-Y_j)\), where
\(Y_j=\min\{z_j,d\}+O(1/m)\). Indeed, just before the response the
two visit counts differ by at most one. The upper endpoint for the
final number in the hit band is \(B-j/2+O(1)\), and its lower endpoint
is \(j/2+O(1)\). Interchanging the bands gives the other orientation.

The probability of that particular singleton history is
\[
 e^{-sL-KY_j}(e^{u/m}-1)
 = e^{-sL-K\min(z_j,d)}\,u/m+O(m^{-2}).
\]
For an \(\HH\)-hit replace \(u\) by \(v\) and \(K\) by \(-K\).
Each band supplies a Riemann sum at spacing \(1/m\). The functions
are uniformly Lipschitz in \(z\) on bounded intensity sets, including
the clipping point. Adding the no-hit term gives \eqref{eq:R} with
error \(O(1/m)\). This calculation holds even at \(d=s\), and for a
balanced list with \(d=0\) up to the rounding of an odd budget.
Lemma~\ref{lem:coupling} transfers it to the finite experiment.
For an initially dangerous lot the event of at most one hit bounds
joint loss from above. Initially safe lots have zero loss.

For \(0\le d\le8/5\), every release path visits each band at least
\(m(s-d)-1\ge m\) times. If \(u+v>256\), the first \(m\) entries
in the permutation of the more error-prone band contain a hypergeometric
number of errors with mean \(\mu>128\) and variance at most \(\mu\)
by nonpositive pairwise covariance. A release requires at most one in
this prefix, so its probability is at most
\(\mu/(\mu-1)^2\le128/127^2<1/100\).
Even the pure-pair minimum \(2e^{-s}-e^{-2s}\) exceeds \(1/100\)
throughout our interval. Thus this tail cannot increase the limiting
worst risk. The constant 256 only serves to make the uniform split
explicit.

For the bounded part use symmetry to take \(u\ge v\). Along a ray
from \eqref{eq:line}, scale both rates by \(c\ge1\). With
\(y=\min(z,d)\) the two hit terms including the exponential factor
are proportional to \(c\exp[-c(sL\pm Ky)]\). On the boundary
\(sL-|K|y\ge(s-d)L>1\), so each term is nonincreasing in \(c\).
The no-hit term decreases too. Hence the worst upper bound lies on
\eqref{eq:line}. This ray argument is only used for bounded shifts.

\subsection{A pairwise lower bound for arbitrary feedback}

Fix a boundary pair \(u\ge v\), and give its two orientations equal
mass. In each orientation use the rounded counts of
Lemma~\ref{lem:coupling}, with one extra error in each band.
They fit because the boundary rates are at most one. Any single
correction leaves both normalised counts at least at their respective
boundary values. Therefore joint false release coincides with at most
one hit for the rule that holds on the second. It suffices to bound the
average probability of this event in the independent experiment.

For fixed \(u>v>0\), Chen, Lin and Zhang's Bernoulli corollary
\cite[p.~18 of the preprint]{chen} shows that choosing the arm more
likely to have the larger rate maximises the probability of at least two hits.
Let \(a,h\) be the visit counts divided by \(m\). On misses alone the
log odds that \(\A\) has the larger rate are \(-K(a-h)\). Replacing
one \(\A\)-miss by a hit adds \(2K d_{K,m}\) to these log odds, where
\[
 d_{K,m}=\frac{1}{2K}\log\frac{e^{u/m}-1}{e^{v/m}-1}
 \ \xrightarrow{m\to\infty}\ \frac{\log(u/v)}{2K}=d_K .
\]
The rule balances visits on misses. After a single \(\A\)-hit it chooses
\(\A\) if \((a-h)/2<d_{K,m}\) and \(\HH\) if \((a-h)/2>d_{K,m}\),
with either choice at equality. Interchange the arms for an \(\HH\)-hit.
Replacing the exact finite threshold \(d_{K,m}\) by its limit \(d_K\)
can change the rounded allocation. A fair initial randomisation between
the rule and its reflection equalises the risks. We prove the required
lower bound directly.

\newpage
\begin{lemma}[Two orientations]\label{lem:pair}
For any adaptive rule making \(B\) trials in the independent
experiment, the mean probability of at most one hit over the two
orientations is at least \(R_s(K,d_K)\).
\end{lemma}

\begin{proof}
Fix the seed. The no-hit path in scaled visit counts \((a,h)\)
runs from \((0,0)\) to \((s+w,s-w)\) in axis steps of length \(1/m\).
Factor out \(e^{-sL}\). The no-hit cost is \(\cosh(Kw)\).
A sole \(\A\)-hit on this path with terminal split \((s+Y,s-Y)\)
costs
\[
 \tfrac12\big\{(e^{u/m}-1)e^{-KY}+(e^{v/m}-1)e^{KY}\big\}
 \ \ge\ g(Y)/(2m).
\]
Since \(Y\le s-h\), this is at least \(f(h)/m\), where
\[
 f(x)=\tfrac12g\bigl(\min\{d_K,s-x\}\bigr).
\]
The corresponding cost for an \(\HH\)-hit is at least \(f(a)/m\).
The function \(f\) is nondecreasing, convex and continuously
differentiable. The two pieces join at a stationary point of \(g\)
if there is a join. It is constant at \(K=0\), and the convention
at \(K=1\) just gives \(g(s-x)/2\).

Summing the costs of all possible first-hit positions gives at least
the path integral of \(f(h)\,da+f(a)\,dh\). With \(c=\min(a,h)\), set
\[
 P(a,h)=2\int_0^c f(x)\,dx+|a-h|f(c).
\]
For \(a\ge h\), \(P_a=f(h)\) and
\(P_h=f(h)+(a-h)f'(h)\le f(a)\) by convexity. The reflected bounds
hold on the other side and the derivatives match on the diagonal.
Thus the integral dominates \(P\) at the endpoint.

By symmetry take \(w\ge0\). The derivative with respect to \(w\) of
\(\cosh(Kw)+P(s+w,s-w)\) is
\[
 K\sinh(Kw)-2w f'(s-w)\ge0,
 \qquad
 2f'(s-w)=K\max\{0,u e^{-Kw}-v e^{Kw}\}\le K^2 .
\]
The minimum is at \(w=0\). Restoring the exponential factor gives
exactly \(R_s(K,d_K)\). The bound holds seed by seed, hence under
arbitrary randomisation.
\end{proof}

Averaging over the two orientations and their frozen placements and using the comparison
lemma now gives
\[
 r_{\rm ad}\ \ge\ \max_{0\le K\le1} R_s(K,d_K)-O(1/m+1/t).
\]
The error term is uniform since the boundary intensities are bounded.
It remains to show that a single shift reaches this benchmark.

\section{A single shift for all contrasts}\label{sec:saddle}

Keep \(s,\rho\) fixed. Write
\[
 J(K,d)=1+\int_0^s g(\min\{z,d\})\,dz,\qquad
 p=sb,\qquad D_1(K,d)=pJ+\partial_K J .
\]
Here and below \(L=1+b-bK\) varies with \(K\). The derivative of
\(R_s(K,d)\) at a fixed shift has the sign of \(D_1\).
We need a shift for which the worst contrast also chooses that shift.

\begin{lemma}[One crossing]\label{lem:cross}
For \(0\le d\le8/5\) the function \(D_1(K,d)\) is strictly decreasing
in \(K\), except in the degenerate case \(b=d=0\).
\end{lemma}

\begin{proof}
Put \(y=\min\{z,d\}\). Differentiate under the integral, which has
smooth dependence on \(K\) at fixed \(d\). Dividing the integrand of
\(\partial_K D_1\) by \(\cosh(Ky)>0\) gives
\begin{equation}\label{eq:deriv}
 Ly^2-2y-pb-pKy+
 \{p(Ly-1)-2by-Ky^2\}\tanh(Ky).
\end{equation}
If the coefficient of \(\tanh(Ky)\) is nonpositive, an upper bound is
\(y^2-2y+by^2-sb^2\). Otherwise use \(\tanh(Ky)\le Ky\) and expand
\(L\). The same upper bound then needs the additional terms
\[
 bKy\{s((1+b)y-2)-3y\}-sb^2K^2y^2-K^2y^3 .
\]
The positive part of the expression in braces is at most
\((7y-10)_+\) since \(b\le1,\ s\le5\). Complete squares separately
in \(b\) and \(bKy\). In either case \eqref{eq:deriv} is at most
\[
 y^2-2y+\frac{y^4+(7y-10)_+^2}{4s}<0\qquad (0<y\le8/5).
\]
Indeed \(y^2-2y\le-2y/5\), \(y^4\le(8/5)^3y\),
\((7y-10)_+\le3y/4\) and
\(\big((8/5)^3+(9/16)(8/5)\big)/14<2/5\).
For \(d>0\) strict negativity holds almost everywhere in the integral.
For \(d=0\) the exact derivative is \(-s^2b^2\).
\end{proof}

\subsection{Existence and uniqueness}

First suppose \(b>0\). At \(K=0\), \(D_1(0,d)=s^2b(1+b)>0\).
The function \(d_K\) increases continuously from \(1/(1+b)\) to
infinity because \(1/L\) is nondecreasing and \(\atanh(x)/x\)
increases strictly for \(0<x<1\). For \(0<K<1\) and \(d=d_K<s\),
\[
 L\sinh(Kd)=K\cosh(Kd),\qquad
 \int_0^d g(y)\,dy=1,\qquad g(d)=Q_K .
\]
Consequently \(J=2+(s-d)Q_K\) and
\(\partial_d J=(s-d)g'(d)=0\).
Differentiating along \(d_K\) therefore gives the same first derivative
as holding \(d\) fixed. With \(Q=Q_K\),
\[
 Q'=-\frac{bL+K}{Q},\qquad
 d_K'=\frac{1+b}{KQ^2}-\frac{d_K}{K}.
\]
It follows that the left side of \eqref{eq:root} is \(QD_1(K,d_K)\).

To obtain a sign change inside the range of Lemma~\ref{lem:cross},
consider \(d_K=8/5\). Then \(K>8/9\) since
\(d_{8/9}\le9\log(17)/16<8/5\). Moreover
\[
 Q=\frac{K}{\sinh(8K/5)}<\frac{23}{50}=:c .
\]
For the first inequality compare the exponential series at \(128/45\)
through degree seven to 17. For the second use the decreasing ratio
\(x/\sinh(8x/5)\) and the series for \(\sinh(64/45)\) through degree
seven. Since \(bL+K=(1+b)(b+(1-b)K)\), we obtain
\begin{align*}
 QD_1(K,d_K)
 &\le 2sbc+(s-8/5)
 \left\{sbc^2-\frac{(1+b)(8+b)}9\right\}\\
 &\hspace{2em}{}-1-b+\frac95 c^2 .
\end{align*}
The right side is convex in \(s\). At each endpoint \(7/2,5\) it
increases in \(b\) on \([0,1]\), because the derivative is least at
\(b=1\) and there equals
\(2sc+(s-8/5)(sc^2-11/9)-1>0\).
Its values at \(b=1\) are respectively \(-0.79198\) and \(-0.22192\).
Hence \(D_1(K,d_K)<0\) at the proposed cutoff.

Continuity supplies a root \(K_*\) with \(d_*<8/5\).
At that fixed shift Lemma~\ref{lem:cross} makes the root the unique
maximiser over the entire boundary. At that contrast, \(\min(z,d_*)\)
minimises \(g(y)\) over \(y\le z\) for each \(z\).
These are the two inequalities of \eqref{eq:saddle}.
If two roots in the stated range gave two such saddles, their values
would coincide and each would maximise the risk at the other's shift.
Strict uniqueness at fixed shift precludes this. When \(b=0\) take
\(d=1\). Now \(D_1(0,1)=0\), and the same lemma makes \(K=0\)
the maximiser. At zero contrast every shift has the same value.

This proves the adaptive part of Theorem~\ref{th:main} by the two
comparisons in Section~\ref{sec:pair}. For \(b>0\), \(K_*>0\) implies
\(g(y)<g(0)=L_*\) for \(0<y\le d_*\). Thus
\[
 V_\rho(s)<e^{-sL_*}(1+sL_*)\le e^{-s}(1+s).
\]
For \(b=0\) the value is \(e^{-s}(1+s)\).
On \(0\le d\le8/5\), Lemma~\ref{lem:cross} gives quasi-concavity
in \(K\), and the sign of \(g'(d)\) gives quasi-convexity in \(d\).
Sion's theorem \cite[Theorem~3.4]{sion} thus also yields minimax
equality on this rectangle. The cutoff argument locates the saddle
and shows why the restriction on \(d\) can be removed.

\subsection{Preselection and inversion}

The upper comparison with \(d=0\) gives \(e^{-sL}(1+sL)\), maximised
at \(L=1\). For the converse use the two pure orientations, with the
same extra errors as before. Condition on a preselected list. If the
unit-rate band receives \(n\) visits and \(x=n/m\), the independent
probability of at most one hit is
\[
 e^{-x}\{1+n(e^{1/m}-1)\}\ge F(x).
\]
The two possible efforts average to \(s\). The tangent to \(F\) at
\(s\) lies below \(F\) on \([0,\infty)\). Indeed \(F''(x)=(x-1)e^{-x}\)
gives convexity for \(x\ge1\). On \([0,1]\) the difference from the
tangent is concave, and the check at zero reduces to
\(e^{-s}(1+s+s^2)\le1\), true at \(7/2\) and decreasing thereafter.
Averaging the two tangent bounds, then the list randomisation, and
applying Lemma~\ref{lem:coupling} completes Theorem~\ref{th:main}.

\begin{proof}[Proof of Corollary~\ref{cor:cap}]
The representation \(V_\rho(s)=\max_K R_s(K,d_K)\) is continuous
in \((\rho,s)\) by compactness, since \(\min(z,d_K)\) has continuous
endpoint extensions. At fixed contrast the derivative in \(s\) is
\[
 e^{-sL}\bigl[g(\min(s,d_K))-LJ(K,d_K)\bigr].
\]
It is at most \(-e^{-11}/2\). In fact \(g(\min(s,d_K))\le L\),
\(1\le L\le2\), and the first unit of the integral contributes at
least \(e^{-1}/2\) since \(u\ge1/2\). The maximum inherits this
uniform rate of decrease. The derivative of \(F\) is bounded away
from zero in magnitude on the same interval. At \(7/2\) even the
pure-pair lower bound exceeds \(1/20\), and at 5 the balanced upper
bound is smaller. The crossings therefore exist and are unique with
uniform margins at the endpoints.

Taking efforts on either side of a crossing at distance a sufficiently
large constant times \(1/m+1/t\) overcomes the uniform error in
\eqref{eq:rate}. Round the budgets outwards by at most one unit and
use monotonicity under padding. This gives the two cap estimates.
The numerical brackets are checked by the rational enclosures in
Section~\ref{sec:replay}.
\end{proof}

\section{Exact budgets for 20,000 documents}\label{sec:finite}

We return to the opening lot. Write \(A=16{,}000,\ H=4{,}000\)
for the band sizes. The residual test is
\[
 D(k,h)=\one\{k+h\ge200\ \text{or}\ k+16h\ge800\}.
\]
All calculations in this section use finite sampling without replacement.

\begin{theorem}[Three inspection budgets]\label{th:finite}
Under sure service and a risk limit of \(1/20\), the minimum caps on
this lot are 730 for a list, 628 for two blocks and 617 for an adaptive
policy.
\end{theorem}

Table~\ref{tab:caps} gives both sides of each decision. The upper
entry is the maximum risk of a particular policy. The lower entry is
the minimum average risk for a specified adverse distribution at one
fewer inspection. Only the integer caps are asserted to be optimal.

\begin{table}[htbp]
\centering
\caption{Certificates for Theorem~\ref{th:finite}. Entries are
probabilities rounded to ten decimal places. All decisions use integers.
The maximiser is an initial error count pair \((k,h)\).}
\label{tab:caps}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Policy class & \(B\) & Upper at \(B\) & Maximiser & Lower at \(B-1\)\\
\midrule
List &730&0.0499655571&\((0,51)\)&0.0500613990\\
Two blocks &628&0.0499966822&\((197,4)\)&0.0502934696\\
Adaptive &617&0.0499637940&\((16,50)\)&0.0502452068\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Three feasible policies}

Take fresh independent uniform permutations of the low and high
bands. All targets below count \emph{total} visits at completion.
The second finding ends the release path.

\paragraph{List.}
Take 373 low and 357 high records.

\paragraph{Two blocks.}
With probabilities \(6/14,1/14,7/14\), the first block is respectively
262 low, 261 low or 247 high records. After a clean block take all
remaining checks in the other band. After one low finding finish at
429 low and 199 high. After one high finding finish at 210 low and
418 high.

\paragraph{Adaptive.}
In the absence of a finding, inspect 216 low and then 197 high
records. In position \(i=1,\ldots,204\) of the rest, choose low if
\(\lfloor95i/204\rfloor>\lfloor95(i-1)/204\rfloor\) and high otherwise.
This gives 311 low checks on a clean path. At the first finding
replace the remainder with a plan targeting 420 low checks for a low
hit or 216 low checks for a high hit. With \(i,j\) visits already made,
including that hit, clip the target to \([i,617-j]\).
Both targets remain feasible throughout the first 413 inspections,
so those inspections could be done together. Later responses can still
depend on the first hit's position.

\subsection{Counting release paths}\label{sec:paths}

With the seed fixed and placements uniform as in
Section~\ref{sec:pair}, the probability of one specified ordered
history with \(a\) low visits and hits \(x,y\) in the two bands is
\begin{equation}\label{eq:path}
 W_{kh}(a,x,y)=
 \frac{\binom{A-a}{k-x}\binom{H-B+a}{h-y}}
      {\binom Ak\binom Hh}.
\end{equation}
This counts completions, with no factor for hit positions in a
\emph{specified} history. Impossible histories have zero probability.
For a related reduction to counts with Bernoulli arms and regret see
Liu et al.\ \cite[Appendix~A.5]{liu}. Here uniform permutations give
\eqref{eq:path} for a band rule on any fixed placement, even when
errors concentrate on one supplier or template.

Let \(z(a),x(a),y(a)\) abbreviate
\(W_{kh}(a,i,j)D(k-i,h-j)\) for hit patterns
\((0,0),(1,0),(0,1)\), respectively, with \(k,h,B\) understood.
For a list the risk on this placement is
\begin{equation}\label{eq:list}
 z(a)+a x(a)+(B-a)y(a).
\end{equation}
For an adaptive rule, record the no-hit split and for each position
on the no-hit path the terminal split if the only finding occurs there.
The no-hit split contributes one \(z\). Each position contributes
one \(x\) or \(y\) evaluated at its own terminal split. Later visits
on this branch must all be clean. Their order does not affect
\eqref{eq:path}. Another finding precludes loss. Average across
lotteries when necessary.

It suffices for all our upper witnesses to check
\(0\le k\le201,\ 0\le h\le51\). Beyond either cutoff, a single repair
always leaves danger, including at the cutoff. For a band of size \(n\)
with \(j\) visits, the all-zero factor in \eqref{eq:path} decreases
with the number \(r\) of errors. For one specified hit the ratio on
increasing \(r\) by one is
\[
 \frac{(r+1)(n-r-j+1)}{r(n-r)}\le1
 \quad\text{if}\quad (r+1)j\ge n+1
\]
on the positive support with \(r<n\). The factor stays zero once
that support ends. Every contributing split satisfies
\(202a\ge A+1\) and \(52(B-a)\ge H+1\). Reducing a coordinate above
its cutoff to that cutoff cannot decrease the sum of path costs.
The rectangle has 2,404 initially dangerous cells. Summing the paths
with the common denominator in \eqref{eq:path}, multiplied by the
lottery mass if needed, gives the upper column of Table~\ref{tab:caps}.

\subsection{Why one fewer check cannot work}

For each class in Table~\ref{tab:priors} first choose the counts, then
place these errors uniformly in the two bands. Denote the averages of
\(z,x,y\) under this distribution by \(Z,X,Y\). For any policy the
worst risk is at least the average. Minimise the latter with the seed
fixed. Averaging over seeds cannot improve the deterministic minimum.
Explicit policy probabilities therefore need never be optimised in
the converse.

\begin{table}[htbp]
\centering
\caption{Adverse distributions at the smaller caps.
Each triple gives (low errors, high errors, mass in thousandths).
The masses certify an obstruction and need not be fitted frequencies.}
\label{tab:priors}
\small
\begin{tabular}{@{}lrlll@{}}
\toprule
Class & Cap & First triple & Second triple & Third triple\\
\midrule
List &729&\((0,51,479)\)&\((201,0,521)\)&\\
Two blocks &627&\((16,50,483)\)&\((197,4,68)\)&\((198,3,449)\)\\
Adaptive &616&\((16,50,476)\)&\((196,5,524)\)&\\
\bottomrule
\end{tabular}
\end{table}

For a list at cap \(B=729\), minimise \eqref{eq:list} with averaged
costs over the \(B+1\) splits.

For the adaptive case take \(B=616\). At a no-hit prefix of \(i\) low
and \(j\) high visits, let \(U(i,j)\) be the least sum of full path
costs for its continuations, without conditioning on reaching the
prefix. Set \(U(i,B-i)=Z(i)\). Backwards induction gives
\begin{equation}\label{eq:dp}
 U(i,j)=\min\left\{
 \begin{aligned}
 &U(i+1,j)+\min_{i+1\le a\le B-j} X(a),\\
 &U(i,j+1)+\min_{i\le a\le B-j-1} Y(a)
 \end{aligned}\right\}.
\end{equation}
For a low visit the miss branch gives the first continuation and the
hit branch chooses any reachable final split, with no more findings.
Its probability includes the prefix through \eqref{eq:path}.
The high choice is symmetric. Each pair of continuation choices can
be implemented on the two disjoint branches. Thus \(U(0,0)\) is
exactly the minimum prior risk. Adjacent range minima can be combined
one level at a time in \(O(B^2)\) arithmetic operations.

For two blocks at \(B=627\), write \(i,B-b'\) for the initial low
and high counts. The reachable terminal low counts form \([i,b']\).
If the first block is clean, write \(a\) for the intended low total.
The prior minimum is the minimum over \(0\le i\le a\le b'\le B\) of
\begin{align}
 &i\min_{i\le j\le b'}X(j)+(B-b')\min_{i\le j\le b'}Y(j)
 \nonumber\\
 &\qquad {}+ Z(a)+(a-i)X(a)+(b'-a)Y(a).
 \label{eq:block}
\end{align}
The first two terms handle each possible first-block singleton, since
its position within a band gives the same cost for a given terminal
split. The remaining terms account for a clean first block and at
most one second-block hit. The three choices can be made separately.
Allowing different initial sizes or named positions does not lower
this minimum.

For clarity, the complete computation for \eqref{eq:block} covers
\(\binom{630}{3}=41{,}476{,}260\) triples. For fixed \(i,b'\), let
\(Z_0,X_0,Y_0\) be the separate minima on an integer interval
\([\ell,r]\subseteq[i,b']\). The second line of \eqref{eq:block} is
at least
\[
 Z_0+(\ell-i)X_0+(b'-r)Y_0+(r-\ell)\min(X_0,Y_0).
\]
Indeed replacing each cost by its minimum gives an affine lower
bound in \(a\) whose minimum is at an endpoint. Start with a feasible
all-high list as incumbent. Discard an interval if this lower bound
plus the first line cannot improve the incumbent. Otherwise halve the
interval recursively, evaluating singletons exactly. The intervals
partition all possible \(a\)'s for every \(i,b'\).

Multiplying by 1,000 times the product of the denominators in
\eqref{eq:path} for the prior's support permits integer comparisons in
all three calculations. The resulting lower column of
Table~\ref{tab:caps} exceeds \(1/20\) in each case.
Padding excludes all smaller budgets, proving Theorem~\ref{th:finite}.

\section{Service, residual risk and work}\label{sec:service}

\subsection{Allowing occasional holds on good lots}

Keep the safety requirement \eqref{eq:risk} at \(1/20\).
Allow arbitrary release decisions on a preselected list, subject to
\(\Pr(G\mid E)\ge1-\delta\) for \emph{each} fixed \(E\) with
\(|E|\le1\). This changes the operational promise even if the chance
of an unnecessary hold looks small.

\begin{proposition}\label{prop:relaxed}
At \(\delta=1/100\) the minimum preselected cap is 622.
\end{proposition}

\begin{proof}
For sufficiency choose a row of Table~\ref{tab:service} in proportion
to its integer mass, and use uniform permutations within bands.
Release on no findings and hold on two or more. The singleton
decisions are specified by the row. The largest hold probability on
a good lot is below \(0.009969\). The calculation of
Section~\ref{sec:paths}, omitting singleton paths marked for holding,
gives worst joint risk below \(0.04999936\) at \((201,0)\).
The same tail inequalities hold for every row.

\begin{table}[htbp]
\centering
\caption{A 622-inspection lottery. The actions apply when the only
finding is in the indicated band. Divide masses by \(10{,}000{,}001\).}
\label{tab:service}
\small
\begin{tabular}{@{}rrllr@{}}
\toprule
Low visits & High visits & Low hit & High hit & Mass\\
\midrule
235 & 387 & Hold & Release & 6,786,832\\
328 & 294 & Release & Release & 1,256,220\\
328 & 294 & Hold & Hold & 100\\
419 & 203 & Release & Hold & 470,793\\
418 & 204 & Release & Hold & 1,486,056\\
\bottomrule
\end{tabular}
\end{table}

For necessity pad any shorter list to \(B=621\), retaining its original
decision if desired. Fix a seed and write \(i,j=B-i\) for its split.
Let \(c\) be the hold indicator on a clean history. Write \(f,g\) for
the fractions of singleton positions in the respective bands that
would trigger holding, arbitrary for an empty band. Against a single
error placed uniformly in one band the two hold probabilities are
\[
 P_A=(1-i/A)c+(i/A)f,\qquad P_H=(1-j/H)c+(j/H)g .
\]
Next consider 201 low errors or 51 high errors, uniform in their band.
Each placement remains dangerous after at most one correction.
For \(n\) records, \(k\) errors and \(\ell\) draws write
\[
 Z_n(k,\ell)=\binom{n-\ell}k\bigg/\binom nk,\qquad
 X_n(k,\ell)=\ell\binom{n-\ell}{k-1}\bigg/\binom nk .
\]
The following are lower bounds on the two risks, counting only clean
and singleton release paths.
\begin{align*}
 R_A&=(1-c)Z_A(201,i)+(1-f)X_A(201,i),\\
 R_H&=(1-c)Z_H(51,j)+(1-g)X_H(51,j).
\end{align*}
Each singleton position in the affected band has equal probability
under the corresponding prior. This is why the fractions suffice
even when decisions depend on named identities.

For nonnegative \(\lambda,\nu\) and \(0\le w\le1\), every feasible
list distribution must satisfy
\begin{equation}\label{eq:dual}
 \delta\ \ge\
 \min_{i,c,f,g}\left\{wP_A+(1-w)P_H+
 \lambda(R_A-1/20)+\nu(R_H-1/20)\right\}.
\end{equation}
The expectation of the bracket over the seed is at most \(\delta\).
For its minimum it suffices to check \(0\le i\le621\) and
\(c,f,g\in\{0,1\}\) by affinity. Taking
\[
 (\lambda,\nu,w)=10^{-9}
 (145941536,\ 108498938,\ 787165465)
\]
gives a minimum above \(0.01002334\) over these \(622\cdot8\)
choices. This contradicts the required hold bound.
\end{proof}

The strict 617 policy remains feasible under relaxed service, so even
here it saves at least five slots compared with the best list.
The strict 628 policy uses six more than that list. These comparisons
do not determine either relaxed adaptive optimum. The small mass in
Table~\ref{tab:service} matters. Moving its 100 units to the other
328-low row makes the risk on 51 high errors exceed \(1/20\).

\subsection{What a release means}

For a fixed \(E\) with positive release probability \(p\), conditional
risk equals its joint loss probability divided by \(p\). If 201 low
records are wrong, the 730 policy releases with probability about
\(0.0496175\). Every such release remains unacceptable. With exactly
200 low errors, release has probability \(0.0506048\)
and joint loss probability \(0.0086721\), since a single repair takes
the count below 200. Neither the worst-case guarantee nor the finite
examples estimate the frequency of bad lots among future releases.

Counting before correction would even invalidate the comparison with
\(5\%\). At \((16,49)\) the 617 policy releases with probability
\(0.0536979\), but the joint loss probability is \(0.0144305\).
Using the first finding incorrectly also matters. Exchanging the
targets 420 and 216, leaving the rest of the policy unchanged,
raises the risk at \((0,51)\) from \(0.04345\) to \(0.27520\).

\clearpage
\subsection{Escalation can reverse the comparison}

Charge a hold at a full census of the lot. Let \(p_B\) denote
the hold probability. When each release uses all \(B\) checks, the
expected total number of records inspected is
\begin{equation}\label{eq:work}
 B+(20{,}000-B)p_B .
\end{equation}
This accounting includes the records already checked and ignores
differences in time per record. It makes no claim about the safety
of a subsequent release following escalation.

\begin{table}[htbp]
\centering
\caption{Expected total inspections for fixed error counts, including
the census on hold. Values from \eqref{eq:path} and \eqref{eq:work},
rounded to whole records. These are designed scenarios.}
\label{tab:work}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Low errors & High errors & List & Two blocks & Adaptive\\
\midrule
0 &0 &730&628&617\\
10&0 &1,145&1,077&1,076\\
0 &10&5,018&5,219&5,269\\
16&4 &3,874&3,027&2,936\\
16&50&19,241&19,031&19,032\\
\bottomrule
\end{tabular}
\end{table}

For Table~\ref{tab:work}, sum the same release paths without the
danger multiplier to obtain \(1-p_B\). With ten high errors,
\(p_{730}\simeq0.22250\) and \(p_{617}\simeq0.24002\).
In general the 617 policy reduces expected work exactly when
\[
 p_{617}-p_{730}<\frac{113(1-p_{730})}{20{,}000-617}.
\]
Thus a smaller initial cap can increase the total workload.

\paragraph{Inspection quality.}
A fixed cluster of errors poses no problem for the placement model.
A shared blind spot among inspectors does. If with probability
\(\epsilon\) every error is reported clean and left unfixed, the
joint risk on an initially dangerous lot is at least \(\epsilon\)
under the strict rule. Repeated readings need not remove this event.

Even a positive reliability assumption needs care. Suppose each
erroneous encounter is reported and repaired correctly with conditional
probability at least \(\eta\) given the lot, the complete policy seed
and the past, with clean answers correct and no collateral changes.
Fix a seed whose ideal path either holds or releases safely.
For the strict rule it suffices to agree on every erroneous encounter
up to the ideal stop, at most two. The chain rule gives probability
at least \(\eta^2\) of doing so. If \(r\) is the perfect-inspection risk,
the faulty risk is at most \(1-\eta^2(1-r)\). An average detection
rate does not imply this conditional floor. Even \(\eta=0.95\) and
\(r=0.05\) give only \(0.142625\) from this bound.

A missing document, a misvalued nominal weight or a change to other
records during repair can defeat the intended interpretation.
For example, a record entered as 1 in place of 800 may pass the
frozen-weight test as a lone missed error. The results require a
reconciled frame. They supply no measured performance of a particular
extractor, financial savings, or validation of a production workflow.

\clearpage
\section{Reproducing the certificates}\label{sec:replay}

The source archive contains all inputs. After unpacking, inspect the
scripts and run the following command at the level of \texttt{main.tex}
with Python 3.11 or later and assertions enabled.
\begin{center}
\texttt{python3 -E -B anc/verify.py}
\end{center}
The scripts run serially using the standard library, with no
external data, solver or network. A successful run ends with
\texttt{PASS all checks}. The file \texttt{anc/index.json} gives
the inventory, digests and reader instructions. Compile
\texttt{main.tex} with pdfLaTeX, with shell escape disabled, repeating
until references stabilise. The checks run locally and separately from
typesetting.

\paragraph{Finite evidence.}
The integer calculations in \texttt{finite.py} are part of the proof
of Theorem~\ref{th:finite} and Proposition~\ref{prop:relaxed}.
They check each inequality before formatting the tables.
The scripts \texttt{independent.py} and \texttt{check\_blocks.py}
use conditional sampling products and different recursions as
floating-point cross-checks. The former also enumerates the \(2^7\)
binary action trees of depth three, \(2^6\) labellings and
\((3!)^2\) band orders in a separate six-record test. The posterior
recursion agrees exactly with its exhaustive prior optimum \(5/27\).
The script \texttt{challenges.py} checks the relaxed dual by minimising
over each type of history separately, tests small interval searches
and detects the deliberately altered decisions in
Section~\ref{sec:service}.

\paragraph{Analytic evidence.}
The proof of the common saddle and the approximation is mathematical.
The numerical inequalities in its application are certified by
\texttt{limits.py}. For \(0\le x\le12\), the exponential series through
degree 64 is a lower bound. Adding
\[
 \frac{x^{65}}{65!}\frac{1}{1-x/66}
\]
gives an upper bound by the ratios of the remaining terms. To enclose
\(d_K\) at rational endpoints use
\(e^{2Kd_K}=(L+K)/(L-K)\). Enclose \(Q_K\) by integer square roots.
Opposite certified signs in \eqref{eq:root} enclose the unique root,
and monotonicity of \(L,Q_K,d_K\) bounds the value there. At each
proposed effort bracket we check opposite strict inequalities against
\(1/20\). Figure~\ref{fig:bands} is regenerated by
\texttt{figure.py} from \eqref{eq:R}. Its plotted points do not
establish an extremum. No part is formalised in a proof assistant.

\section*{Contributions and use of AI}

The author posed the question and authorised the study. OpenAI Codex
developed the model, service condition, proofs, example and tests,
searched the literature, wrote and ran the code and drafted the text
and figure. In one conversation ChatGPT Pro reviewed the initial PDF,
then its supporting files, then the corrected PDF and a response to
the objections. Codex completed the literature comparison, revised
the exposition and reran the checks. The present preprint has had
no further AI review, independent human verification or peer review.

\end{document}